\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={The sharp intrinsic quadratic centering gap for symmetric octagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Cstar}{C_*}
\PaperTitle{The sharp intrinsic quadratic centering gap for symmetric octagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{4 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $V(K)$ be the vertex index of an origin-symmetric planar convex body and
let $W(K)$ restrict the enclosing polygons to origin-centered quadrilaterals.
Conditional on the earlier hexagon minimum, pentagon bound and complete
quadrilateral equality classification, we determine the sharp local coefficient
of $W(K)-V(K)$ in linear Banach--Mazur distance from an affine-regular hexagon.
Over genuine origin-symmetric octagons the coefficient is $9/64$.
The upper comparison covers arbitrary approaching sequences, including
multiscale endpoint degenerations. It compares centered enclosures at the same
radial sum, retains the exact contact switches and combines a metric dual
inequality with a sharp square identity. An explicit polynomial octagon family
attains the coefficient asymptotically. No effective radius or exact
finite-neighborhood bound with coefficient $9/64$ is asserted.
\end{abstract}
\PaperAssuranceStatus{The main result is a provisional candidate theorem,
conditional on the stated earlier candidate results for the hexagon.
Adversarial AI component and manuscript reviews and exact finite calculations support
specified arguments, identities and enclosure predicates; they do not certify
the continuous proof or its imported premises. Further qualified human or
appropriate mechanical verification is still needed before the result can be
treated as established. No qualified human
mathematical examination or formal proof verification is documented.}

\section{The intrinsic constant and the comparison mechanism}\label{sec:introduction}

For an origin-symmetric planar convex body $K$, let $N_K$ denote its gauge.
For a polygon $P$ put
\[
 c_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P),\qquad
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\\#\operatorname{vert}P=4}}c_K(P).
\]
The sum counts the distinct extreme vertices of the polygon. In particular,
an extra point on an edge is not an extra vertex. The vertex index $V$ was
introduced in~\cite{BL}; $W$ is the restricted quantity used here. Both are
linear invariants and $V\le W$.

Fix the affine-regular hexagon and constants
\begin{equation}\label{eq:constants}
 H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\},\quad
 \rho=\sqrt2,\quad \tau=\rho-1,\quad T=1+\rho,\quad
 B=\frac T2,\quad \Cstar=3+2\rho.
\end{equation}
We use the linear Banach--Mazur distance
\[
 d_{\rm BM}(K,H)=\inf\{\lambda\ge1:H\subset AK\subset\lambda H,
                                      \ A\in\operatorname{GL}_2(\R)\},
 \qquad \delta(K)=d_{\rm BM}(K,H)-1.
\]
A genuine symmetric octagon has eight actual vertices, in four opposite
pairs. Define its sharp local centering-gap coefficient by
\begin{equation}\label{eq:intrinsic-constant}
 C_{\rm oct}^*=\lim_{r\downarrow0}\ 
 \sup_{\substack{K\text{ genuine origin-symmetric octagon}\\0<\delta(K)\le r}}
 \frac{W(K)-V(K)}{\delta(K)^2}.
\end{equation}
The supremum is nondecreasing in $r$, so the extended limit exists.

\paragraph{Conditional premises.}
The proof uses the following earlier results as named premises.
\begin{itemize}
\item[(H1)] $V(H)=W(H)=\Cstar$, and every genuine pentagon enclosing $H$
has cost at least $6$~\cite[Theorem 1.1 and Section 5]{Hexagon}.
\item[(H2)] Up to a linear symmetry of $H$ and cyclic vertex labels,
every enclosing polygon of $H$ with actual-vertex cost $\Cstar$ is the
quadrilateral $\overline P(Q,S)$ below.
The final paragraph of~\cite[Lemma 3.1]{FirstOrder} reduces its symmetry images
to $R^j\overline P(Q,S)$, for $j=0,1,2$, where
\begin{equation}\label{eq:equality-family}
 \begin{split}
 R(x,y)&=(x-y,x),\\
 \overline P(Q,S)&=\left(
 \left(\frac z{z-1},\frac S{z-1}\right),(0,Q),
 \left(-\frac z{z-1},-\frac Q{z-1}\right),(0,-S)\right),\\
 Q,S&\ge1,\qquad z=Q+S=T.
 \end{split}
\end{equation}
This is the source's parametrization written with $z=T$; then
$1\le Q,S\le\rho$. This complete equality classification is used throughout.
\end{itemize}
These are conditional imports, not results re-proved below. In particular,
the value in (H1) differs from the value $6$ asserted for affine-regular
hexagons in the abstract and Remark 2 of~\cite{BL}; the correction and exact
value are the subject of~\cite{Hexagon}.

\begin{theorem}\label{thm:main}
Assume \textup{(H1)} and \textup{(H2)}. Then
\[
                         C_{\rm oct}^*=\frac9{64}.
\]
Equivalently, every sequence of genuine origin-symmetric octagons with
$0<\delta(K_n)\to0$ satisfies
\[
 \limsup_{n\to\infty}\frac{W(K_n)-V(K_n)}{\delta(K_n)^2}\le\frac9{64},
\]
and an explicit polynomial family attains equality in the limit.
\end{theorem}

The mechanism is a comparison at the \emph{same radial sum}. An unrestricted
minimum near an equality polygon in~\eqref{eq:equality-family} has two radial
vertices with parameters $Q,S$. Necessary side inequalities give a lower
bound for its other two vertices. We compare this bound with a feasible
centered polygon having the same $z=Q+S$. Thus no estimate for the radial
drift of an arbitrary minimizing polygon is needed. The two star corners
must choose their contacts independently. Those choices restrict the
interval of products $QS$ on which a second-order improvement is possible.
A metric dual inequality bounds the intrinsic distortion, and one square
identity produces $9/64$. The crux is Lemma~\ref{lem:center-max} and
the competitor bound~\eqref{eq:orientation-competition}: together they reduce
the quotient to $\Gamma(u)/\ell_0(u)^2\le9/64$, with equality at
$u=\rho/(5-\rho)$ and $k=\tau$, where the ordinary and cap orientations tie
at first order.

Two complications require separate arguments. The third orientation has
radial points on short caps rather than at ordinary cusps; its generic cap
polynomial has the concavity that excludes a quadratic contribution.
An inserted vertex can also move tangentially much farther than its normal
height. Exact product squares, rather than a Taylor remainder at the
larger scale, handle these multiscale paths. Sections~\ref{sec:split}--\ref{sec:sharp-square}
give the ordinary comparison and sharp optimization;
Sections~\ref{sec:cap}--\ref{sec:coverage} supply the remaining coverage.
Section~\ref{sec:sharpness} constructs the extremizing family.

The earlier first-order analysis~\cite{NoLinearGap} and uniform quadratic
bound~\cite{Uniform} supply the geometric reset and clipping methods.
We state their precise uses below and give the additional exact identities
needed for a sharp intrinsic coefficient. The result is a local asymptotic
constant. It asserts neither an effective radius nor the finite-neighborhood
inequality $W-V\le(9/64)\delta^2$ without an error term.

\section{Localization, collars and actual metric inequalities}\label{sec:preliminaries}

\subsection{Localization at the equality family}

If $K\subset L\subset(1+h)K$, their gauges differ by multiplicative factors
between $1$ and $1+h$. Applying the same comparison to enclosures, with a
scalar dilation when necessary, proves the continuity of $V$ and $W$ at
$H$. For bodies in a fixed neighborhood of $H$, a bounded cost bounds
every enclosure vertex, since the bodies have a common inradius. A minimum
therefore exists after taking a convergent finite list of vertices.

\begin{lemma}\label{lem:localization}
Under \textup{(H1)} and \textup{(H2)}, every unrestricted minimum sufficiently
near $H$ is a quadrilateral. Along any sequence tending to $H$, its vertices
approach the compact union in~\eqref{eq:equality-family}. Centered minima
approach its subfamily $Q=S=B$.
\end{lemma}
\begin{proof}
Each vertex of an enclosing polygon has gauge at least $1$, after redundant
vertices are deleted. Thus six or more vertices cost at least $6$. A triangle
enclosing an origin-symmetric body has cost at least $6$: if the barycentric
coordinates of the origin are $\lambda_i$, symmetry and containment imply
$N_K(p_i)\ge(1-\lambda_i)/\lambda_i$, and the sum is at least $6$.
Nearby centered constructions have cost tending to $\Cstar<6$.
If minimizing pentagons occurred arbitrarily near $H$, a bounded vertex list
would converge to a polygon enclosing $H$. A redundant limiting slot
would remove a contribution at least $1$ from a limiting total $\Cstar$,
contradicting $V(H)=\Cstar$; a genuine pentagon contradicts (H1).
The same argument excludes loss of a vertex in a quadrilateral limit.
Consequently the limit is a minimum quadrilateral, and (H2) applies.
Its centered members have $Q=S$.
\end{proof}

Put $L=z-1$ and
\begin{equation}\label{eq:radial-square}
 G(z)=z+\frac{2z}{z-1},\qquad
 G(z)-\Cstar=\frac{(z-T)^2}{z-1}.
\end{equation}
All contact calculations take place in a compact outer collar
\begin{equation}\label{eq:collar}
 |z-T|\le\kappa,\qquad |Q-S|\le\tau+\kappa,
 \qquad \frac74<L^2<\frac94,
\end{equation}
with a smaller inner collar and independent inner and outer transverse
intervals. Choose the outer collar first and the inner collar second.
Every reset segment from the inner collar stays in the outer one. Notice
that raw $Q$ or $S$ may be slightly below $1$; only their limiting values
are constrained by (H2). The collar is not a rectangle containing $(1,1)$.

\subsection{Quantitative control of sandwich maps}

\begin{lemma}\label{lem:near-identity}
If a body is multiplicatively $O(h)$-close to $H$, every sandwich map with
distortion $1+O(h)$ is, after an automorphism of $H$, $I+O(h)$.
The constants are uniform. Maps arbitrarily close to the distance infimum
can be used; attainment of that infimum is unnecessary.
\end{lemma}
\begin{proof}
The sandwich bounds both the map and its inverse, and compactness makes
every limit an automorphism of $H$. Its automorphism group is finite.
Remove the limiting automorphism. Each of the following exposing forms has a unique maximizing vertex on $H$. If $A=I+M$, these forms
$(2,-1),(3,-1),(-1,2),(-1,3)$ give, respectively,
\[
 2M_{11}-M_{21},\quad3M_{11}-M_{21},\quad
 -M_{12}+2M_{22},\quad-M_{12}+3M_{22}
\]
as the support changes of $AH$. Each is $O(h)$; solving these two pairs
controls all four entries. Compactness makes the conclusion uniform.
\end{proof}

Here is the tangent metric system that will be used only when its
coefficients are bounded. In the split chart write
\begin{equation}\label{eq:fixed-split}
 K_e=\conv\{\pm e_1,\pm e_2,\pm v,\pm w\},\qquad
 v=(1-ae,1-be),\quad w=(-1+ce,de),\quad E=d-c>0.
\end{equation}
For a map $I+eM$, write
$M=\left(\begin{smallmatrix}\alpha&\beta\\\gamma&s\end{smallmatrix}\right)$.
The six limiting facet bands can be read directly from the following active
tests. Here $j=(1,1)$ and the actual polar forms are
\[
 \begin{aligned}
 n_0&=(1,(1-A_0)/B_0),&n_1&=((1-B_0)/A_0,1),\\
 n_2&=(-(1-de)/(1-ce),1),&n_3&=(-1,c/d),
 \end{aligned}
\]
with $A_0=1-ae$, $B_0=1-be$. Antipodal tests give the same conditions.
The table lists the coefficient that must be nonnegative for an inner test
$(I+eM)^{-1}h\in K_e$, and the quantity that must be at most $\ell$ for an
outer test $(I+eM)k\in(1+\ell e)H$.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Inner point and facet&Inner coefficient&Corresponding outer test\\
\midrule
$e_1,n_0$&$\alpha$&$e_1$: $x$\\
$e_2,n_1$&$s$&$e_2$: $y$\\
$e_2,n_2$&$s-\beta$&$e_2$: $y-x$\\
$j,n_0$&$\alpha+\beta-a$&$v$: $x$\\
$j,n_1$&$\gamma+s-b$&$v$: $y$\\
$e_1,-n_2$&$\alpha-\gamma+E$&$w$: $y-x$\\
\bottomrule
\end{tabular}
\end{center}
The remaining short-facet inner test, $e_1,-n_3$, gives
$d\alpha-c\gamma\ge0$. These necessary tests give
\begin{equation}\label{eq:metric-bands}
 \begin{gathered}
 0\le\alpha,\ s,\ s-\beta,\ \alpha+\beta-a,
               \ \gamma+s-b,\ \alpha-\gamma+E\le\ell,\\
                         d\alpha-c\gamma\ge0.
 \end{gathered}
\end{equation}
The two additional outer tests, $e_1$ against $x-y$ and $w$ against
$-x$, give $\alpha-\gamma\le\ell$ and $\alpha-c\le\ell$.
They follow, respectively, from
$\alpha-\gamma+E\le\ell$, $E\ge0$, and from
$\alpha\le\ell$, $c\ge0$. Thus neither is an additional restriction on
the closed genuine tangent cone used below.

We use these bands as necessary inequalities for actual sandwich maps,
including zero coefficients and limiting contact ties. We do not assert
a general converse for an arbitrary boundary tangent direction. The upper
metric bounds in Sections~\ref{sec:sharpness} and~\ref{sec:benchmark} use
their explicit positive-$c$ maps, checked against every actual inner and
outer facet. For those fixed, nondegenerate directions, residuals of size
$O(e^2)$ can be repaired by a scalar shrink of the inner model, changing
the distortion by $O(e^2)$. This fixed-direction repair is not used
uniformly when a short facet degenerates.

Normalize $E=1$ and put $k=c$, so $d=k+1$. Two consequences of
\eqref{eq:metric-bands} are
\begin{equation}\label{eq:metric-duals}
 \ell\ge\frac{k}{k+1},\qquad (k+2)\ell\ge k+1-b.
\end{equation}
For the first, the split constraint gives $\gamma\le d\alpha/c$ when
$c>0$, while $\alpha-\gamma+1\le\ell$ and $\alpha\le\ell$ imply the claim;
the $c=0$ endpoint is $\ell\ge0$, already implied by $0\le\alpha\le\ell$. For the second, add the split
constraint, $d(\alpha-\gamma+1)\le d\ell$, and
$\gamma+s-b\le\ell$, using $s\ge0$. These are dual certificates consisting
of actual inequalities with nonnegative weights.

\subsection{The ordinary transverse reset}\label{subsec:reset}

We record the reset argument from~\cite[Sections 3.1--3.2]{Uniform}, itself
adapting~\cite{NoLinearGap}, since its uniform domain matters here.
Give the four sides of an actual enclosing quadrilateral $P=(p,q,r,s)$
body contacts $h_A,h_B,h_C,h_D$, respectively. For fixed $q,s$ set
\[
 p^*=(qh_A)\cap(sh_D),\qquad r^*=(qh_B)\cap(sh_C).
\]
The notation denotes lines, and these relaxed stars need not enclose $K$.
At the limiting orientation the necessary side inequalities are
\begin{equation}\label{eq:necessary-wedges}
 \begin{aligned}
 (Q-1)p_x+p_y&\ge Q,& Sp_x-p_y&\ge S,\\
 -Qr_x+r_y&\ge Q,&(1-S)r_x-r_y&\ge S.
 \end{aligned}
\end{equation}
The determinants are $-L,L$. Positive combinations, with coefficients
$1/L$ at the limit, give the selected polar form at each actual star
at least its value at the relaxed star. The coefficients remain positive
on the fixed collar. Each corner can choose its contacts independently.

For two actual polar forms $\ell_1,\ell_2$, use coordinates
\[
 Q=\tfrac12(\ell_1+\ell_2)q,\quad \xi=(\ell_1-\ell_2)q,
 \qquad S=-\tfrac12(\ell_1+\ell_2)s,\quad \zeta=(\ell_1-\ell_2)s.
\]
Then $N_K(q)\ge Q+|\xi|/2$ and $N_K(s)\ge S+|\zeta|/2$ globally;
other polar forms may also be active. At shape zero,
$q=(\xi,Q+\xi/2)$ and $s=(\zeta,-S+\zeta/2)$. Direct differentiation
of the two intersection systems gives
\begin{equation}\label{eq:reset-cancellation}
 dp_x^*=dr_x^*
 =-\frac{(Q-\tfrac12)d\xi+(S-\tfrac12)d\zeta}{L^2}.
\end{equation}
Thus the transverse derivatives of their selected sum cancel for every
$z$ in the collar, not just at $T$. All contact systems and polar-pair
coordinate maps have determinants bounded away from zero there.
Choose the outer transverse collar so that each of the finitely many
star-sum branches has both derivatives of absolute value less than $1/4$;
then choose the inner collar and finally the small shape neighborhood.
The maximum of the branches has the same Lipschitz bound. If $F$ is that
maximum, the necessary wedges imply
\begin{equation}\label{eq:reset-lower}
 c_K(P)\ge z+F(Q,S,0,0)+\tfrac14(|\xi|+|\zeta|).
\end{equation}
This is a lower bound on every actual nearby polygon. It does not assume
that a reset polygon is feasible. Small fixed tilts in an edge chart are
allowed: first choose their bound, then the outer collar, the inner collar,
and the shape neighborhood, in that order. This supplies the uniform
reset used below, including the edge-chart versions in~\cite[Sections 5--6]{Uniform}.

\section{The split chart: an exact centered comparison}\label{sec:split}

We first treat orientation $j=2$. Use absolute coordinates
\[
 \begin{gathered}
 v=(A_0,B_0),\quad w=(-1+g,d_0),\quad h=\frac{1-d_0}{1-g},\\
 A_0=1-ae,\quad B_0=1-be,\quad g=ce,\quad d_0=de.
 \end{gathered}
\]
Here and below $B_0$ is a body coordinate, distinct from $B=T/2$.
The four actual polar forms are
\begin{equation}\label{eq:split-polar}
 \begin{aligned}
 n_0&=(1,(1-A_0)/B_0),&n_1&=((1-B_0)/A_0,1),\\
 n_2&=(-h,1),&n_3&=(-1,g/d_0).
 \end{aligned}
\end{equation}
Thus $N_K(x)=\max_{0\le i\le3}|n_ix|$. The first three forms converge
to the old polar vertices; the fourth is bounded by the convexity cone.
The reset radial vertices are $q=-Qv,s=Sv$; their gauges are exactly $Q,S$.
Put $\pi=QS$. The fixed side-contact list is
$(-e_1,-e_2,e_1,e_2)$ on $pq,qr,rs,sp$. The two contacts $-e_1,e_2$ give
\begin{equation}\label{eq:fixed-star}
 p^*=\left(
 \frac{A_0S[(A_0-B_0)Q-1]}{A_0Q+B_0S-1},
 \frac{B_0Q[1+(A_0-B_0)S]}{A_0Q+B_0S-1}\right),
 \qquad r^*=-p^*(S,Q).
\end{equation}
With the selected polar form $n_2=(-h,1)$ the total reset value is
\begin{equation}\label{eq:Ff}
 F_f(z,\pi)=z\frac{N}{D},
\end{equation}
where
\begin{align*}
 D={}&A_0B_0z^2+(A_0-B_0)^2\pi-(A_0+B_0)z+1,\\
 N={}&A_0B_0z^2
 +\pi(A_0-B_0)\{(A_0+B_0)(B_0-A_0h)+(A_0-B_0)\}\\
 &+z(A_0^2h-A_0+B_0^2-B_0)+1-A_0h-B_0.
\end{align*}
In particular $D\to L^2>0$ uniformly.

Replacing the fixed contact at either star by $w$ or $-w$ gives two
\emph{independent} comparisons. Their first-order increments are
\begin{equation}\label{eq:contact-increments}
 \frac{ze}{L^2}(QE-d),\qquad \frac{ze}{L^2}(SE-d).
\end{equation}
Their exact signs are the signs of
$(A_0Q-1)d_0-B_0Qg$ and $(A_0S-1)d_0-B_0Sg$; the positive smooth
multipliers tend to $z/L^2$. Consequently a lower bound that retains both
corners contains the positive parts separately, rather than the positive
part of their sum.

Let $F_m$ be the branch with both moving contacts. Normalize the actual
anchors $(-w,e_2)$. Its diagonal has coordinates
\[
 \widehat A=\frac{A_0}{1-g},\qquad
 \widehat B=B_0+\frac{A_0d_0}{1-g},
\]
and its selected polar form becomes $(-1,1)$. Thus it is the same kernel
as~\eqref{eq:Ff} with $h=1$ and these transformed coordinates. Exactly,
\begin{equation}\label{eq:moving-negative}
 \partial_\pi F_m
 =-\frac{\widehat A\widehat Bz^2(\widehat A-\widehat B)^2
                 [ (\widehat A+\widehat B)z-2]}{D_m^2}\le0.
\end{equation}

\begin{lemma}[Exact branch maximum at the center]\label{lem:center-max}
For each $z$ in the collar, the centered choice selected by containment has
actual cost
\[
                  F_c(z)=\max\{F_f(z,z^2/4),F_m(z,z^2/4)\}.
\]
For every actual quadrilateral in orientation $2$, with reset variables
$z,\pi$, one therefore has
\begin{equation}\label{eq:same-z-gap}
 W(K)-c_K(P)\le
       [F_f(z,z^2/4)-F_f(z,\pi)]_+.
\end{equation}
\end{lemma}
\begin{proof}
At $Q=S=z/2$ write $X=QA_0,Y=QB_0$. The fixed centered polygon's
directed excess at $w$ is
\[
 R_0=\frac{(X-1)d_0-Yg}{Y}.
\]
The moving centered polygon's excess at the omitted point $-e_1$ is
\[
            -\frac{YR_0}{Y(1-g)+Xd_0}.
\]
The denominator is positive. Choose the fixed polygon if $R_0\le0$ and the
moving polygon if $R_0\ge0$. Every other noncontact incidence and every
corner turn has positive limiting margin, so this choice is an actual
centered enclosure. The selected forms give its true gauges. For the
potentially coalescing normal, with $\theta=g/d_0$, the comparison is
\[
 (n_3-n_2)p=-(1-\theta)
                  \left(p_y+\frac{d_0p_x}{1-g}\right)\le0;
\]
the bracket has a positive limit. The remaining signed forms have strict
limiting gaps. This verifies the actual maximum formula, including the
contact switch. No dilation is used.

The necessary wedges bound an actual polygon below by each of $F_f,F_m$
at its own product, and retain the independent mixed branches as well.
If the moving branch supplies the central maximum,
\eqref{eq:moving-negative} says that its value at $\pi\le z^2/4$ is at
least its centered value. Otherwise the fixed branch gives
\eqref{eq:same-z-gap}. The reset penalty in~\eqref{eq:reset-lower} is
nonnegative and may be discarded.
\end{proof}

The relative estimate needed for very short heights follows from an exact
identity, not from a Taylor remainder at the body's largest scale. Put
\[
 C_f=\frac{A_0B_0z[(A_0+B_0)z-2]}{D^2}>0.
\]
Differentiating~\eqref{eq:Ff} gives
\begin{align}
 \partial_\pi F_f
 &=C_f\{(1-h)(A_0-B_0)(A_0z-1)-z(A_0-B_0)^2\}\\
 &=C_f\left\{-z\left(A_0-B_0-
       \frac{(1-h)(A_0z-1)}{2z}\right)^2
             +\frac{(1-h)^2(A_0z-1)^2}{4z}\right\}.
 \label{eq:relative-square}
\end{align}
Since $1-h=(d_0-g)/(1-g)$, uniformly as the body tends to $H$,
\begin{equation}\label{eq:height-bound}
       (\partial_\pi F_f)_+
             \le\left(\frac\rho4+o(1)\right)(d_0-g)^2.
\end{equation}
In particular this remains useful when $d_0-g\ll\delta(K)$.

For bounded coefficients in~\eqref{eq:fixed-split}, direct expansion of
the same exact derivative yields
\begin{equation}\label{eq:fixed-product}
 \partial_\pi F_f
 =e^2\frac{2z(b-a)\{E(z-1)-z(b-a)\}}{(z-1)^3}+O(e^3).
\end{equation}
At $z=T$ positivity requires $0<b-a<(2-\rho)E$. This is the only ordinary
branch that can contribute to the sharp constant.

\section{The metric dual and the sharp square}\label{sec:sharp-square}

Normalize $E=1$ and write $u=b-a$, $k=c$, $d=k+1$. For a sequence with
positive normalized quadratic gap, the independent corner increments
\eqref{eq:contact-increments} force the limiting constraints
\begin{equation}\label{eq:plateau}
                    Q,S\le k+1.
\end{equation}
Indeed a fixed positive violation costs order $e$, whereas
\eqref{eq:relative-square} permits a gain only of order $e^2$.
This argument applies to limiting $Q,S$; it does not impose exact finite
inequalities on an actual minimizer. Together with (H2), the allowable
product width is
\begin{equation}\label{eq:product-width}
 \begin{cases}
 \tau^2/4,&k\ge\tau,\\
 (k-\tau/2)^2,&\tau/2\le k\le\tau,\\
 0,&k\le\tau/2.
 \end{cases}
\end{equation}
In the last case the centered moving branch and
\eqref{eq:moving-negative} give zero contribution, including the flat
interval where both moving contacts are active. Thus no uniqueness of
the centered first-order minimizer is required.

Across the full width,~\eqref{eq:fixed-product} gives the possible coefficient
\begin{equation}\label{eq:Gamma}
                  \Gamma(u)=\frac{u(2-\rho-u)}{4\rho},
             \qquad 0\le u\le2-\rho.
\end{equation}
The competing centered cap orientation must also be considered. If an actual
minimum localizes at orientation $2$, we use the two one-sided estimates
\begin{align*}
 V(K_e)&\ge\Cstar+B(a+b-\rho)e+o(e),\\
 W(K_e)&\le\Cstar+B\{-2a+b+\min(0,k-1)\}e+o(e).
\end{align*}
The first follows from the actual-corner lower bounds
in~\cite[equations (24)--(26)]{Uniform}, with its diagonal increments
replaced by $(-ae,-be)$ and $(g,d)=e(k,k+1)$. More exactly, the centered
orientation-2 coefficient is
$B\{a+b+\max(-\rho,-(2k+1))\}$, whose value is at least $B(a+b-\rho)$
for every $k$. The lower value $B(a+b-\rho)$ equals this centered coefficient
only for $k\ge\tau/2$.
Nonnegative radial excess in~\eqref{eq:radial-square} and the reset bound
preserve the stated lower estimate for actual minima.
The second estimate is supplied by the clipped cap value
in~\cite[equation (31)]{Uniform} and its feasible centered constructions
in~\cite[Section 6, equation (38)]{Uniform}, with the same sign conversion.
Since $V\le W$, these estimates imply
\begin{equation}\label{eq:orientation-competition}
                 3a\le\rho+\min(0,k-1)
\end{equation}
in the limiting tangent data. Only $k\ge\tau/2$ can have a positive
plateau width; nevertheless the one-sided comparison is valid for all $k$.
Only a non-strict inequality is used, so ties are included.

For $k\le1$, insert $b=a+u$ and~\eqref{eq:orientation-competition} into
the second metric dual in~\eqref{eq:metric-duals}. It gives
\begin{equation}\label{eq:Lmetric}
 \ell\ge\mathcal L(k,u)
 =\frac{2k+4-\rho-3u}{3(k+2)}
 =\frac23-\frac{\rho+3u}{3(k+2)}.
\end{equation}
This positive function is increasing and concave in $k$ on the relevant
interval. At $k=\tau$ it equals
\[
                         \ell_0(u)=\frac\rho3-\tau u.
\]
The sharp algebraic comparison is
\begin{equation}\label{eq:sharp-square}
 \frac9{64}\ell_0(u)^2-\Gamma(u)
                 =\frac{[(5-\rho)u-\rho]^2}{64}\ge0.
\end{equation}
For $\tau\le k\le1$, equations~\eqref{eq:Gamma}--\eqref{eq:sharp-square}
prove the desired quotient bound. For $k\ge1$ the first metric dual gives
$\ell\ge1/2$, so
\[
 \frac{\Gamma(u)}{\ell^2}
 \le\frac{(2-\rho)^2}{4\rho}<\frac9{64}.
\]
For the partial plateau put $\lambda=(2k-\tau)/\tau\in[0,1]$.
Its numerator is at most $\lambda^2\Gamma(u)$. Concavity gives
\[
 \mathcal L(k,u)\ge\lambda\mathcal L(\tau,u)
             +(1-\lambda)\mathcal L(\tau/2,u)\ge\lambda\ell_0(u),
\]
so the same square applies. This also treats sequences converging to either
plateau boundary: the upper width is a continuous function and all corner
penalties were retained before taking limits.

\subsection{The other ordinary orientation}

Orientation $0$ reduces to orientation $2$ by an exact anchor change when
the tangent data are bounded. It is useful to distinguish the exact map
from its first-order coefficients. For $v=(A_0,B_0)$,
$w=(-1+g,d_0)$ put $K_0=A_0d_0+B_0(1-g)$. The map $[w\ v]^{-1}$
gives, after the corresponding labels,
\begin{equation}\label{eq:exact-relabel}
 v'=\left(\frac{A_0}{K_0},\frac{1-g}{K_0}\right),\qquad
 w'=\left(-\frac{B_0}{K_0},\frac{d_0}{K_0}\right).
\end{equation}
For fixed split coefficients its \emph{leading} coefficients are
\begin{equation}\label{eq:tangent-relabel}
            a'=a-b+E,\quad b'=d-b,\quad c'=E,\quad d'=d.
\end{equation}
Equation~\eqref{eq:tangent-relabel} is not an exact finite-parameter identity.
The exact change preserves $V,W$ and $\delta$ and exchanges the relevant
ordinary contact systems.

If $g\gg\delta$, this reanchoring need not preserve a bounded tangent
description. Instead use its product derivative directly. Put
$c_0=1-g$, $\Delta_0=A_0-c_0$, $\zeta=(1-A_0)/B_0$ and
\[
 D_0=A_0c_0z^2+\Delta_0^2\pi-K_0(A_0+c_0)z+K_0^2.
\]
The moving-contact branch satisfies the exact identity
\begin{equation}\label{eq:row0-negative}
 \partial_\pi F_0=
 \frac{zc_0\Delta_0[(A_0+c_0)z-2K_0]
             [\zeta(A_0z-K_0)-\Delta_0]}{D_0^2}.
\end{equation}
Here $\Delta_0=g+O(\delta)>0$, $\zeta=O(\delta)$, and the last bracket
is $-g+O(\delta)<0$. The fixed branch has the corresponding negative
square. Hence this regime contributes no positive quadratic gap.

\section{The cap orientation has no quadratic contribution}\label{sec:cap}

Write absolute shape coordinates $v=(1+\xi_0,1+\eta_0)$ and
$w=(-1+g,d_0)$, and set
$h_0=\max(|\xi_0|,|\eta_0|,|g|,d_0)$. The insertion has $d_0-g>0$,
and the actual turn at $-e_1$ gives
$g(1+\eta_0)-\xi_0d_0>0$. For small $h_0$ these imply
$-2h_0d_0\le g<d_0$, and hence $|g|\le C d_0$ uniformly on the chart.
The full-objective clipping argument
in~\cite[Section 4.2]{Uniform} uses the polar radial wedge and the
selected star sum together. For clarity, if $\theta=g/d_0$, its two
limiting exterior slopes are
\[
 \frac{2\theta-1}{L^2}-\theta\le-\frac37,\qquad
 \frac{2\theta-1}{L^2}+1-\theta\ge\frac37
\]
on~\eqref{eq:collar}; small extensions of $0\le\theta\le1$ are harmless.
Thus clipping cannot increase the lower objective and leaves
\begin{equation}\label{eq:cap-coordinates}
 q=(-Q+gu,d_0u),\quad s=(S-gv_0,-d_0v_0),\qquad
 0\le u\le Q,\quad0\le v_0\le S.
\end{equation}
Their radial cost is $z$. This clipping concerns the entire lower
objective; clipping a radial gauge alone would not justify it.

The two same-ray endpoints $(u,v_0)=(0,0),(Q,S)$ admit exact centered
matching polygons. To see their centering property, use the contact basis
$(-e_2,v)$. The selected star normal becomes $(-1,1)$. A convenient
general ray kernel is
\begin{equation}\label{eq:ray-kernel}
 \mathcal R=z+
 \frac{z\{(z-\alpha)(2\beta+\gamma\alpha)
       +\beta(\beta-1)z+\gamma(\beta-1)(\beta+1)\pi\}}{D_1},
\end{equation}
where $\gamma\alpha+\beta=1$ and, explicitly,
\begin{equation}\label{eq:D1}
 D_1=\alpha^2+\beta z^2-\alpha(\beta+1)z+(\beta-1)^2\pi.
\end{equation}
Near the hexagon its derivative is
\[
 \partial_\pi\mathcal R
 =-\frac{z^2\beta(\beta-1)^2[(\beta+1)z-2\alpha]}{\alpha D_1^2}\le0.
\]
Here $\alpha,\beta>0$ and $(\beta+1)z-2\alpha>0$ on the small collar.
The four contact equalities hold exactly; the other twenty-eight
body-point/side incidences and the turns have positive limiting margins.
The asserted selected star form also has a strict limiting gauge margin.
Thus same-ray centering is feasible and gives the true cost, with no
dilation.

We give the generic cap calculation, rather than specializing the
diagonal to a one-parameter slice. In the preceding contact basis write
$-q=(x,y)$ and $s=(X,Y)$. The selected star sum is exactly
\begin{equation}\label{eq:cap-exact}
 F=\frac{2Xy+X+y-Xx-yY}{Xy-xY+x+Y-1}
  +\frac{2xY+x+Y-Xx-yY}{xY-Xy+y+X-1}.
\end{equation}
Its denominators stay away from zero on the collar, even at $g=d_0=0$;
there is no $g/d_0$ denominator. At $x=y=Q,X=Y=S$, put
\[
 x=Q+R_0+\xi,\quad y=Q+R_0-\xi,\quad
 X=S+Z_0+\eta,\quad Y=S+Z_0-\eta.
\]
The linear variation is $-2(R_0+Z_0)/L^2$, and the quadratic variation is
\begin{equation}\label{eq:cap-hessian}
 \frac{2(R_0+Z_0)^2}{L^3}
 -\frac{2(2Q-1)(2S-1)(\xi+\eta)^2}{L^3}.
\end{equation}
There is no mixed radial-transverse term. For example at $R_0=Z_0=0$,
put $a_1=(1-2S)\xi+(2Q-1)\eta$ and
$b_1=-(2S+1)\xi+(2Q+1)\eta$. The denominators in~\eqref{eq:cap-exact}
are $L\pm a_1$ and the numerators are $z\pm b_1-4\xi\eta$.
Their second coefficient is
$2(za_1^2-La_1b_1-4L^2\xi\eta)/L^3$, which is the transverse term
in~\eqref{eq:cap-hessian}.

In a balanced leading direction let
$v=(1+A_1e,1+B_1e)$, $g=G_1e$, $d_0=2G_1e$.
For $U=u+v_0$ the quadratic coefficient of the total cap objective is
\begin{equation}\label{eq:cap-polynomial}
 \frac{2z^2(B_1/2-A_1)^2}{L^3}
 -\frac{(2A_1^2-A_1B_1)z+G_1(2A_1-B_1)U}{L^2}
 -\frac{2(4\pi-2z+1)(B_1z/2+G_1U)^2}{L^3}.
\end{equation}
Its curvature in $U$ is $-4G_1^2(4\pi-2z+1)/L^3<0$.
Its excess over the chord between $U=0,z$ is
\begin{equation}\label{eq:cap-chord}
              \frac{2G_1^2(4\pi-2z+1)U(z-U)}{L^3}.
\end{equation}
These equations are the cap-polynomial calculation underlying the next
uniform conclusion.

\begin{lemma}[Uniform cap comparison]\label{lem:cap-uniform}
On the fixed collar, let $\Phi(Q,S,u,v_0)$ denote the clipped radial cost
$z$ plus the selected star sum in~\eqref{eq:cap-exact}. Its possible
advantage over the cheaper same-ray endpoint is $o(h_0^2)$, uniformly
along approaching shape sequences. If $h_0\gg\delta$, its minimum is at
a same-ray endpoint for all sufficiently small shapes.
\end{lemma}
\begin{proof}
Put $A_0=1+\xi_0$, $B_0=1+\eta_0$. The change to the contact basis
$(-e_2,v)$ is explicit: with
\[
 \mathbf r=\left(\frac{B_0}{A_0},\frac1{A_0}\right),\qquad
 \mathbf t=\left(d_0-\frac{B_0g}{A_0},-\frac g{A_0}\right),
\]
the two argument pairs of $F$ are exactly
\begin{equation}\label{eq:cap-affine-map}
                   (x,y)=Q\mathbf r+u\mathbf t,\qquad
                   (X,Y)=S\mathbf r+v_0\mathbf t.
\end{equation}
Indeed multiplying either pair by the basis matrix gives the physical
vectors $-q=(Q-gu,-d_0u)$ and $s=(S-gv_0,-d_0v_0)$ in
\eqref{eq:cap-coordinates}. This affine dependence supplies the relative
derivative bounds; independence at $g=d_0=0$ alone would not suffice.

At shape zero the two denominators in~\eqref{eq:cap-exact} are $L$.
The collar is compact and $L$ has a positive lower bound. Thus, after
shrinking the shape neighborhood once, both denominators have absolute
value at least half that bound for the whole clipped box. All fixed-order
derivatives of $F$ are uniformly bounded there. Since $|g|\le Cd_0$,
$\|\mathbf t\|=O(d_0)$. If $J$ is the $4$ by $2$ matrix with columns
$(\mathbf t,0)$ and $(0,\mathbf t)$, the exact chain rule gives
\begin{equation}\label{eq:cap-hessian-chain}
               D^2_{u,v_0}\Phi=J^{\mathsf T}(D^2F)J=O(d_0^2).
\end{equation}
Here the entries of $J$ are independent of $u,v_0$; there are no extra
second-derivative terms. At $x=y=Q$, $X=Y=S$, each first derivative of
$F$ is $-1/L^2$. The mean-value estimate and
\eqref{eq:cap-affine-map} therefore give, uniformly,
\begin{equation}\label{eq:cap-uniform-first}
 \begin{split}
 \Phi_u,\Phi_{v_0}&=\frac{2g-d_0}{L^2}+O(d_0h_0),\\
 \Phi(Q,S,u,v_0)&=\Phi(Q,S,0,0)
                   +\frac{(2g-d_0)(u+v_0)}{L^2}+O(d_0h_0).
 \end{split}
\end{equation}

If $d_0=o(h_0)$, minimizing the displayed linear function over the
box selects a same-ray endpoint, and its uniform error is
$O(d_0h_0)=o(h_0^2)$. If $|2g-d_0|$ exceeds a sufficiently large fixed
multiple of $d_0h_0$, the two derivatives in
\eqref{eq:cap-uniform-first} have the same strict sign throughout the
box; a same-ray endpoint then minimizes exactly.

It remains to consider $d_0\asymp h_0$ and
$2g-d_0=O(d_0h_0)$. Set $h=h_0$ and write, with bounded coefficients,
\[
 A_0=1+A_1h,\quad B_0=1+B_1h,\quad g=G_1h,\quad
 d_0=2G_1h-\chi h^2.
\]
Here $G_1$ is bounded below by a positive constant. Expansion of the
\emph{exact affine map}~\eqref{eq:cap-affine-map} gives
\[
 \begin{split}
 x&=Q+h\{(B_1-A_1)Q+G_1u\}
       +h^2\{(A_1^2-A_1B_1)Q+
                    [G_1(A_1-B_1)-\chi]u\}+O(h^3),\\
 y&=Q+h(-A_1Q-G_1u)
       +h^2(A_1^2Q+A_1G_1u)+O(h^3),
 \end{split}
\]
and the analogous formulas with $Q,u$ replaced by $S,v_0$.
Substituting these into the first and second variations of $F$ displayed
above yields the quadratic coefficient
\begin{equation}\label{eq:cap-imbalance}
                   P(U)+\frac{\chi U}{L^2},\qquad U=u+v_0,
\end{equation}
where $P$ is the polynomial in~\eqref{eq:cap-polynomial}. Thus the
imbalance contributes only a linear term in $U$; the remainder is
$O(h^3)$ uniformly for all bounded coefficients and all cap variables
in the fixed box.

There is no need to assert joint concavity after perturbation. The
two \emph{pure} cap derivatives suffice. The second variation
\eqref{eq:cap-hessian}, together with the exact chain rule, gives
\begin{equation}\label{eq:cap-separate-concavity}
 \Phi_{uu},\Phi_{v_0v_0}
   =-\frac{4g^2(2Q-1)(2S-1)}{L^3}+O(d_0^2h_0)<0
\end{equation}
uniformly in this regime. The product $(2Q-1)(2S-1)$ is bounded below
by a positive constant on the collar, and $g\asymp d_0$.
Separate concavity places a minimum at one of the four corners of the
box. At the two mixed corners $U=Q$ or $S$, the excess over the chord
between $U=0,z$ is, by~\eqref{eq:cap-chord} and
\eqref{eq:cap-imbalance},
\[
           \frac{2G_1^2(2Q-1)(2S-1)QS}{L^3}h^2+O(h^3)>0.
\]
Thus the mixed corners are more expensive than the cheaper same-ray
endpoint. This completes the three regimes.

For the intrinsic conclusion, the diagonal changes and $d_0-g$ are
$O(\delta)$. If $h_0=O(\delta)$, the comparison just proved is
$o(\delta^2)$. If $h_0\gg\delta$, then
$g\sim d_0\sim h_0$ and $|2g-d_0|\asymp h_0\gg d_0h_0$, so the
exact monotonicity regime applies. The same-ray kernel and its feasible
centered match already proved above convert these lower-objective
comparisons into the asserted bound for the actual centering gap.
\end{proof}

\section{Insertion along an edge}\label{sec:edge}

Use actual corner anchors and write
\begin{equation}\label{eq:edge-data}
 \begin{gathered}
 v=(A_0,B_0),\quad w=(C,\sigma),\quad \Delta=A_0-1,\\
 \eta=C-1-\frac{\Delta\sigma}{B_0}>0,\qquad
 D_g=B_0C-A_0\sigma=B_0-\sigma+B_0\eta.
 \end{gathered}
\end{equation}
The parameter $\eta$ is the insertion height relative to the actual old
edge. After a subsequence and an actual anchor flip we may arrange
\begin{equation}\label{eq:limiting-half-height}
                    \sigma_n\longrightarrow\sigma_0\in[0,1/2].
\end{equation}
This is a \emph{limiting} convention. It is not the false assertion that
each actual $\sigma_n\le1/2$. The actual flip is
\begin{equation}\label{eq:actual-flip}
           (x,y)\longmapsto(x/A_0,B_0x/A_0-y),
 \qquad \sigma'=B_0C/A_0-\sigma.
\end{equation}
Its limiting action is $\sigma_0\mapsto1-\sigma_0$, whereas its finite
action need not be $\sigma\mapsto1-\sigma$. All finite formulas below
use the actual $\sigma$. The two midpoint ordinates can both exceed
$1/2$ by $O(\delta)$, without affecting the limiting collar or its
vanishing width.

The upper polar form is
$n_u=((B_0-\sigma)/D_g,(C-A_0)/D_g)$.
For orientation $0$, reset $q=Qe_2,s=-Se_2$ and use contacts
$(v,-e_1,-v,e_1)$. Put
\[
 D_p=A_0z^2+\Delta^2\pi-B_0(A_0+1)z+B_0^2.
\]
The contact intersections satisfy
\[
 p_x-r_x=\frac{A_0z[(A_0+1)z-2B_0]}{D_p},\qquad
 p_y-r_y=\frac{z[B_0(z-B_0)+(A_0^2-1)\pi]}{D_p}.
\]
Consequently the product derivative of the selected upper-form total is
\begin{equation}\label{eq:edge-product}
 \frac{zA_0\Delta[(A_0+1)z-2B_0]}{D_p^2D_g}
 \left\{\eta(z-B_0)-\frac{\Delta z(B_0-\sigma)}{B_0}\right\}.
\end{equation}
Completing the square in $\Delta$ bounds its positive part by
\begin{equation}\label{eq:edge-square}
       \left(\frac\rho4+o(1)\right)\frac{\eta^2}{(1-\sigma_0)^2}.
\end{equation}
This is a relative height estimate even if $\eta\ll\delta$.

The lower form cannot be discarded. Its difference from the upper form
at a star is exactly
\begin{equation}\label{eq:edge-form-difference}
 (n_l-n_u)(x,y)=\frac{B_0\eta}{\sigma D_g}(\sigma x-Cy).
\end{equation}
At the positive limiting stars the upper form is active precisely when
$Q,S\ge\sigma_0T$. When $\eta\asymp\delta$, a strict limiting violation
adds an order-$\eta$ penalty, too large for an order-$\eta^2$ gain.
When $\eta=o(\delta)$,~\eqref{eq:edge-square} already gives a negligible
contribution. The possible product width is therefore
\begin{equation}\label{eq:edge-width}
                   [B-\max(1,\sigma_0T)]^2.
\end{equation}
The necessary corner inequalities and ordinary reset justify this
comparison for actual polygons. Centered matching uses the upper or
lower form actually selected at the center. For its feasibility one
uses the actual edge incidences in~\cite[Section 6.2, Table 1]{Uniform}:
the four prescribed contacts are exact, and the remaining potentially
zero incidences have the sign of the selected upper/lower form
comparison~\eqref{eq:edge-form-difference}. All other incidences and
turns have strict limiting margins. Thus no selected gauge is silently
substituted for a true cost. The other two edge
orientations have the same three-pair kernel as
\eqref{eq:moving-negative}, hence negative product derivatives.

We give the inner tests behind the intrinsic height bound. Let $I+M$ be a
near-identity sandwich map within $o(\delta^2)$ of the infimum, as in
Section~\ref{sec:coverage}. Write
\[
 M=\begin{pmatrix}p&q\\m&n\end{pmatrix},\qquad
 r=\Delta+p+q,\qquad
 \kappa=\frac{C-1}{\sigma}=\frac{\Delta}{B_0}+\frac{\eta}{\sigma}.
\]
Here $M=O(\delta)$ and $\Delta,B_0-1,\eta=O(\delta)$.
For $\sigma\gg\delta$ and
$\sigma\le1/2+o(1)$, both relevant polar forms are uniformly bounded.
Testing $(I+M)^{-1}e_1$ against the lower facet
$n_l=(1,-\kappa)$ gives
\[
 1-p+\kappa m+O(\delta^2)\le1,
 \qquad p\ge-O(\delta^2/\sigma).
\]
For the upper facet $n_u$, test the other endpoint
$(I+M)^{-1}(1,1)$. Multiplication by $D_g$ gives
\[
 (B_0-\sigma)\left(p+q+\frac{\Delta}{B_0}\right)
 \ge -(B_0-1)\eta-(C-A_0)(m+n)-O(\delta^2).
\]
Since $B_0-\sigma$ is bounded below, this yields
$r\ge-O(\delta^2)$. Finally the outer $x$-strip at $w$ gives
\[
 \begin{aligned}
 \delta+o(\delta^2)&\ge C-1+pC+q\sigma\\
 &=\eta+(1-\sigma)p+\sigma r+O(\delta^2)\\
 &\ge\eta-O(\delta^2/\sigma).
 \end{aligned}
\]
The constants are uniform on this collar. Thus
$\delta\ge\eta-o(\delta)$ whenever $\sigma\gg\delta$.
The remaining scale $\sigma=O(\delta)$ is the bounded split chart.

Thus, from~\eqref{eq:edge-square}--\eqref{eq:edge-width},
the edge contribution is at most
\begin{equation}\label{eq:edge-envelope}
 \max_{0\le\sigma_0\le1/2}
 \frac{\rho[B-\max(1,\sigma_0T)]^2}{4(1-\sigma_0)^2}
                          =\frac\rho{32}<\frac9{64}.
\end{equation}
The function increases to $\sigma_0=1/T=\tau$ and decreases thereafter,
which verifies the displayed maximum directly.

If the lower form is active at the center under
\eqref{eq:limiting-half-height}, the limiting position must be
$\sigma_0=1/2$. Apply the actual flip~\eqref{eq:actual-flip}. Its new
diagonal is $(1/A_0,B_0/A_0)$ and its new insertion is
$(C/A_0,B_0C/A_0-\sigma)$. Direct substitution gives $\eta'=\eta$
exactly. The forms are exchanged, the new upper-form plateau has zero
limiting width, and all its denominators stay bounded. Thus this
midpoint case contributes zero; no exact finite half-height restriction
has been used.

\section{Why the comparisons cover every approaching sequence}\label{sec:coverage}

We now make the multiscale quantifiers explicit. Take any sequence of
genuine symmetric octagons with $\delta_n\downarrow0$, choose sandwich
maps within $o(\delta_n^2)$ of their infima, and normalize by them.
Fixed exposing directions select actual vertices $O(\delta_n)$ from
each of the three vertex pairs of $H$. Reanchoring two such vertices
costs $I+O(\delta_n)$. The remaining pair approaches an edge of $H$;
an interior limiting point would lie strictly inside the nearby bodies
and could not be an actual vertex.
After a subsequence it either has an open-edge limiting position or
approaches an endpoint. An insertion with tangential distance much
larger than $\delta_n$ cannot replace the genuine exposing anchor,
since its exposing deficit is of that larger order. Choose the
incident edge according to the side of approach.

The two-chart normalization in~\cite[Lemma 2.3]{Uniform} already covers
this geometry. The additional estimates here control a shrinking edge
collar when $\sigma\to0$ but $\sigma\gg\delta$; a fixed-collar remainder
alone would not supply that uniform conclusion. This regime is covered
both by Section~\ref{sec:edge} with $\sigma_0=0$ and by the long-tangential
case below. In the endpoint frame write
\begin{equation}\label{eq:absolute-endpoint}
 v=(1-a_0,1-b_0),\quad w=(-1+g,d_0),\qquad
 a_0,b_0=O(\delta_n),\quad E_0=d_0-g.
\end{equation}
The outer strip $-x+y$ and the exact turns give
\begin{equation}\label{eq:closed-cone}
 E_0>0,\quad E_0=O(\delta_n),\quad
                  g(1-b_0)+a_0d_0>0.
\end{equation}
Thus $g\ge-O(\delta_nd_0)$: negative $g$ is negligible at the
intrinsic scale. The closed limiting cone is $g\ge0,E_0\ge0$.
We do not strengthen it to a false strict tangent inequality.

Lemma~\ref{lem:localization} places each actual unrestricted minimum
in one of the three orientation neighborhoods. All reset bounds above
are inequalities for those actual minima, and all central comparisons
are feasible at their same actual radial sum. The possibilities are as follows.

\begin{itemize}
\item In orientation $2$, if $E_0=o(\delta_n)$,
\eqref{eq:relative-square} and the bounded product width give
$W-V=o(\delta_n^2)$. This conclusion uses the height square before
normalization, so no $O(\delta_n^3)$ remainder overwhelms a smaller scale.

\item If $E_0\asymp\delta_n$ and $g=O(\delta_n)$, divide all absolute
shape coordinates by $E_0$. They are bounded. Extract a limiting
tangent direction and a limiting radial product. The actual metric
facets converge to~\eqref{eq:metric-bands}, with $o(1)$ errors, and
the independent contact inequalities converge to the plateau
constraints. Equations~\eqref{eq:fixed-product} and
\eqref{eq:sharp-square}, with the continuous partial-plateau width,
bound the normalized limsup by $9/64$. Zero coefficients and contact
ties pass to this closed cone without choosing a differentiable
minimizing path.

\item If $g\gg\delta_n$ in orientation $2$, then
$\theta=g/d_0\to1$. For $I+M$ the short inner facet yields
$M_{11}\ge\theta M_{21}+O(\delta_n^2)$ and $M=O(\delta_n)$.
Hence $M_{21}-M_{11}\le o(\delta_n)$. The outer test at $w$ gives
\[
 \delta_n\ge E_0+M_{11}-M_{21}+O(g\delta_n)
                \ge E_0+o(\delta_n).
\]
There is no division by $1-\theta$. The full product width is at most
$\tau^2/4+o(1)$, so~\eqref{eq:height-bound} bounds this quotient by
$\rho\tau^2/16<9/64$.

\item In orientation $0$, bounded $g/\delta_n$ permits the exact
relabeling~\eqref{eq:exact-relabel}. If $g\gg\delta_n$,
\eqref{eq:row0-negative} and its fixed-branch counterpart exclude
a positive contribution.

\item The cap orientation is covered by the three analytic regimes in
Section~\ref{sec:cap}, giving $o(\delta_n^2)$.

\item Open-edge limits, and endpoint approaches with edge ordinate
$\sigma\gg\delta_n$, are controlled by the exact edge square, actual
metric height inequality and active plateau in Section~\ref{sec:edge}.
The remaining edge endpoint scale is the bounded split chart.
\end{itemize}

All rational denominators are bounded away from zero on the specified
collars. Degenerate heights were handled before division, by exact
squares or exact derivative signs. Thus these subsequence arguments
do not exchange an uncontrolled pointwise expansion with a global
minimum. Every sequence has a subsequence of one of the listed types,
which proves the upper assertion of Theorem~\ref{thm:main}.

\section{A polynomial extremizing family}\label{sec:sharpness}

Set
\begin{equation}\label{eq:extremal-constants}
 \begin{gathered}
 u_* =\frac{\rho}{5-\rho}=\frac{5\rho+2}{23},\quad
 a_* =\frac{2\tau}{3},\quad b_*=a_*+u_*,\\
 \ell_* =\frac\rho3-\tau u_* =\frac{32\rho-24}{69},\qquad
 \Gamma_* =\frac{u_*(2-\rho-u_*)}{4\rho}
                          =\frac9{64}\ell_*^2.
 \end{gathered}
\end{equation}
For $t>0$ define
\begin{equation}\label{eq:polynomial-family}
 \begin{split}
 v_t&=\left(1-a_*t^2+\tfrac23t^3,
                    1-b_*t^2+\tfrac23t^3\right),\\
 w_t&=(-1+\tau t^2+t^3,\rho t^2+t^3),\\
 K_t&=\conv\{\pm e_1,\pm e_2,\pm v_t,\pm w_t\}.
 \end{split}
\end{equation}
Equivalently, in~\eqref{eq:fixed-split} take
\begin{equation}\label{eq:polynomial-coefficients}
 e=t^2,\quad a=a_*-2t/3,\quad b=b_*-2t/3,
                  \quad c=\tau+t,\quad d=\rho+t.
\end{equation}
Thus $E=1$ and $b-a=u_*$ identically. The four successive turns in a
half-cycle, repeated antipodally, are
\[
 1-(a+b)e,\quad 1+(b-a-d)e+(ad-bc)e^2,\quad
 e,\quad ce+(ad-bc)e^2.
\]
Their leading coefficients are positive. Hence $K_t$ is a genuine
octagon for all sufficiently small positive $t$.

\subsection{The shrinking collar and the feasible endpoint}

For centered polygons in orientation $2$ the fixed branch is active
near its scalar minimum. The centered cap orientation costs more by
$3Bt^3+O(t^4)>0$; the other ordinary orientation costs more by an
order-$t^2$ amount whose coefficient tends to
$B(17+8\rho)/23>0$. These comparisons use the actual moving-contact
branch and the same-ray endpoint in the competing neighborhoods.
The centered reset preserves $Q=S$. Thus $W(K_t)$ is the scalar
minimum of $F_f(z,z^2/4)$ in this neighborhood.

For an unrestricted upper construction take $Q=1,S=z-1$ and use the
actual contact intersections~\eqref{eq:fixed-star}. Its tight omitted
contact condition is
\[
                 S\le\frac{d}{A_0d-B_0c}=\rho+t+O(e).
\]
Both scalar objectives, $F_f(z,z^2/4)$ and $F_f(z,z-1)$, are analytic
in a common compact coefficient neighborhood and have derivative
$G'(z)+O(e)$. Since $G''(T)>0$, their scalar minima lie in
\begin{equation}\label{eq:shrinking-collar}
                         |z-T|\le Ce
\end{equation}
for one constant $C$ independent of small $t$. This follows directly
from $|G'(z)|\ge c|z-T|$ near $T$ and the uniform derivative bound;
local strict convexity also gives uniqueness there.

On this shrinking collar the omitted-contact slack is
$t^3/\rho+O(t^4)>0$. The other potentially ambiguous incidence has
a larger positive leading slack. The prescribed contacts and the two
additional incidences at $q=-v_t$ are exact equalities. All remaining
incidences have positive limiting slack, and all enclosure turns
have positive limits. Thus the endpoint construction is an actual
enclosing quadrilateral throughout~\eqref{eq:shrinking-collar}.
The physical order-$t^3$ contact margins dominate the order-$t^4$
gap calculation.

Integrating the exact product derivative over the product interval,
uniformly on~\eqref{eq:shrinking-collar}, gives
\begin{equation}\label{eq:family-scalar-difference}
 F_f(z,z^2/4)-F_f(z,z-1)=\Gamma_*t^4+O(t^5).
\end{equation}
Here both $u_*$ and $E$ are fixed, so the remainder can even be
bounded by $O(t^6)$ on this collar. The weaker form displayed suffices.
Neither endpoint feasibility nor the constant coefficient in
\eqref{eq:family-scalar-difference} is asserted on a fixed radial
neighborhood. Away from the shrinking collar the quadratic coefficient
depends on $z$.

Since both scalar minima lie in the same collar, a uniform pointwise
comparison bounds the difference of their minima even though their
minimizers need not coincide. The endpoint construction is an upper
bound for $V$, whereas the centered scalar minimum equals $W$.
Consequently
\begin{equation}\label{eq:family-lower-gap}
                   W(K_t)-V(K_t)\ge\Gamma_*t^4+O(t^5).
\end{equation}
We do not need an exact all-orders formula for the unrestricted minimum.

\subsection{An actual metric certificate}

Put $\theta=c/d$ and define
\[
 \gamma=\frac{1+b}{2-\theta},\qquad
 \alpha=\theta\gamma,\qquad
 \ell=\frac{d-b}{2d-c},\qquad
 A_t=\begin{pmatrix}1+\alpha e&0\\\gamma e&1\end{pmatrix}.
\]
The short inner-facet test at $A_t^{-1}e_1$ is exact, and $e_2$ is fixed.
The other inner tests have strict leading margins near the limiting
coefficients; in particular $\alpha-a>0$ and $\gamma-b>0$ there.
For the outer tests the potentially maximal values are exactly
\[
 (-x+y)(A_tw_t)=1+\ell e+c(1-\ell)e^2,\qquad
 (A_tv_t)_y=1+\ell e-a\gamma e^2.
\]
The remaining outer strips have strict first-order slack. Therefore
\begin{equation}\label{eq:family-metric-upper}
 \delta(K_t)\le\ell_*t^2+O(t^3).
\end{equation}
The dual inequality~\eqref{eq:metric-duals}, applied to actual maps
within $o(t^4)$ of the infimum and the coefficients
\eqref{eq:polynomial-coefficients}, gives the matching lower leading
bound. Uniform finite-facet expansions in this compact coefficient
neighborhood have $O(e^2)$ residuals. Hence
\begin{equation}\label{eq:family-metric}
                       \delta(K_t)=\ell_*t^2+O(t^3).
\end{equation}
Combining~\eqref{eq:family-lower-gap}--\eqref{eq:family-metric} yields
\[
 \liminf_{t\downarrow0}\frac{W(K_t)-V(K_t)}{\delta(K_t)^2}
 \ge\frac{\Gamma_*}{\ell_*^2}=\frac9{64}.
\]
The upper theorem already proved in Section~\ref{sec:coverage} gives
the reverse limsup. This proves both sharpness and
Theorem~\ref{thm:main}. In particular
$W(K_t)-V(K_t)=\Gamma_*t^4+o(t^4)$, without an asserted $O(t^5)$
remainder for the actual gap.

\section{Comparison with the earlier positive-gap family}\label{sec:benchmark}

The earlier quadratic-gap family has, after changing the sign of one
generator, the fixed split data $(a,b,c,d)=(9,20,20,40)$.
Its intrinsic distance has leading term $10e$. Indeed the split inner
facet gives $\gamma\le2\alpha$ in the tangent system, while
$\alpha\le\ell$ and $\alpha-\gamma+20\le\ell$ imply $\ell\ge10$.
The choice $(\alpha,\beta,\gamma,s,\ell)=(10,0,20,0,10)$ is feasible.
The fixed-direction finite-facet repair following
\eqref{eq:metric-bands} gives
\[
                       \delta(K_e)=10e+O(e^2).
\]
Conditional additionally on the gap theorem
of~\cite[Theorem 2.1]{QuadraticGap}, its intrinsic quotient is therefore
\[
 \frac1{100}\left(\frac{319\rho}{8}-55\right)
                         \approx0.0139176579963.
\]
This benchmark is strictly smaller than $9/64$. It uses that additional
import only for the displayed old-family gap; neither the upper bound
nor the polynomial sharpness construction in the present theorem uses
the earlier family theorem. The sharp first-order tangent data in
\eqref{eq:extremal-constants} identify one asymptotically extremal
direction. No classification of all higher-order extremal paths is
claimed.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The coefficient concerns genuine origin-symmetric planar octagons approaching
the affine-regular hexagon in linear Banach--Mazur distance. The upper statement
allows arbitrary approaching sequences, and the polynomial construction supplies
the matching asymptotic lower bound. It gives no effective neighborhood or exact
finite-neighborhood inequality with coefficient $9/64$. It does not assert
equality of $V$ and $W$, centeredness of unrestricted minimizers, an extension to
more vertex pairs or curved bodies, or a complete classification of higher-order
extremizing paths. The old quadratic-gap family is used only for the separate
benchmark comparison, not to establish the new attaining family.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and readability
companion~\cite{Readability}. The principal result retains provisional candidate
status conditional on the stated earlier hexagon results. The written argument
supplies the actual-minimum reductions and uniform sequence comparisons; exact
finite calculations support specified identities, facet conditions and enclosure
predicates. They do not mechanically prove the continuous argument or its imported
premises. The accompanying Public Research Assurance Record maps these claims,
evidence and remaining assurance. The protocol is not external accreditation or
certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, checking and exposition.
ChatGPT (OpenAI) provided adversarial AI component review of a precursor
research-proof note. The report identifies the examined edition, actual context
and subsequent corrections. Claude (Anthropic) provided adversarial AI review of the complete first
manuscript, a separate fresh-context exposition assessment, and a subsequent
scoped review of the corrected explanations. The report distinguishes the
examined editions, their actual context and subsequent corrections.
Robert Barritz directed the work, commissioned checks
and review, and retains release and correction responsibility. No qualified human
mathematical examination is documented. AI assessment is not evidence of human
mathematical understanding.

\paragraph{Tools and computational resources.}
Python with SymPy, rational arithmetic and exact arithmetic in $\mathbb Q(\sqrt2)$
checks named identities and finite geometric predicates. Separately written
reviewer programs reconstruct contact intersections, facets and selected costs.
The mathematical overlap and actual context of those checks are recorded; they
are not independent proofs of the whole theorem. High-precision mpmath evaluations
are diagnostics rather than certified global optimization. The earlier NumPy
tangent-model search and thirty linear-program comparisons are historical
exploration, absent from the support replay and not rerun for this edition.
The core finite replay needs the specified local Python packages,
but no solver, accelerator, network connection or external AI service.

\paragraph{Reproducibility and supporting material.}
The article, its sources and the verification report are accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_INTRINSIC_QUADRATIC_SUPPORT_V1_20261104.zip}\\
\nolinkurl{report/PLANAR_INTRINSIC_QUADRATIC_VERIFICATION_REPORT_V1_20261104.pdf}.
\end{quote}
The support's \texttt{README.md} and \texttt{verify\_support.py} separate integrity,
finite exact replay and optional diagnostics. It includes the actual dependency
papers, exact code and results, the received component review, the source-version
map and the assurance record. Hashes identify bytes, rather than establish
mathematical correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal. Cited works,
included dependency materials and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the edition
and affected statement. Robert Barritz retains correction responsibility.
Released editions will be preserved, with substantive corrections linked to the
versions they affect under the response process recorded in the support.

\end{document}